\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=24mm]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Generalized whist on 8n+1 players with games of eight},
  pdfauthor={Christopher Nelson}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\GWhD}{\mathrm{GWhD}}

\title{\textbf{Generalized whist on $8n+1$ players with games of eight}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
Abel, Finizio, Greig and Morales (2009) left $12$ cases open for generalized whist on $8n+1$ players in pairs and $24$ in teams of four. We give explicit schedules for all $36$ cases. Each player rests once in $8n+1$ rounds. Every two players meet seven times, as partners once for pairs or three times for fours. Of the $24$ schedules, $20$ work for both team sizes by splitting each four into consecutive pairs. We construct frames of types $8^q$ and $16^q$ with this property for every odd prime power $q\ge 9$. The remaining constructions use finite starters, including four over nonabelian groups, and recursive fillings. Forgetting teams at $385$ and $553$ gives the two near-resolvable $2$-$(v,8,7)$ designs listed as outstanding by Abel (2017). Assuming the earlier existence results of 1999 and 2009, both team sizes are therefore possible for every $n\ge 1$. An attached Python program builds and checks all $24$ schedules. AI systems produced this work. No person has checked the mathematics.
\end{abstract}

\section{The result}
\label{sec:intro}

\begin{definition}
\label{def:gwhd}
Let $t\in\{2,4\}$ and $v=8n+1$ with $n\ge 1$. A \emph{$(t,8)$ generalized whist tournament design} on $v$ players, written $(t,8)\ \GWhD(v)$, is a list of $v$ rounds with the following properties.
\begin{enumerate}[label=(\roman*),nosep]
\item In each round exactly one player rests, and the other $8n$ players are partitioned into $n$ \emph{games} of eight players. Each game is partitioned into $8/t$ \emph{teams} of $t$ players.
\item Every player rests in exactly one round.
\item Every two players are \emph{partners} (in the same team) in exactly $t-1$ games and \emph{opponents} (in the same game, in different teams) in exactly $8-t$ games.
\end{enumerate}
\end{definition}

This is Definition~1.1 of~\cite{afgm}, taken from~\cite{afgl03}, for $k=8$, parameter $a=1$ and $v\equiv 1\pmod 8$. For $t=4$ the counts are $3$ and $4$, and for $t=2$ they are $1$ and $6$. In both cases every two players are in the same game exactly $7$ times, so forgetting the teams leaves a near-resolvable $2$-$(v,8,7)$ design, a $(v,8,7)$ NRB in the notation of~\cite{abel17}. A $(4,8)\ \GWhD(v)$ is also called a pitch tournament design~\cite{afgm}.

We write a game as $[[a,b,c,d],[e,f,g,h]]$. The two fours give the teams for $t=4$. For $t=2$ we take consecutive pairs $\{a,b\},\{c,d\},\{e,f\},\{g,h\}$. A schedule \emph{for fours and pairs} works with both readings. This is the \emph{nested} property of~\cite[p.~82]{afgm}.

\begin{theorem}
\label{thm:main}
\begin{enumerate}[label=(\alph*),nosep]
\item For each $v\in\{177, 249, 305, 377, 385, 465, 473, 489, 497, 537, 553, 897\}$ there is a schedule for fours and pairs on $v$ players. In particular a $(2,8)\ \GWhD(v)$ and a $(4,8)\ \GWhD(v)$ exist.
\item For each $v\in\{185, 265, 297, 745, 1705, 1745, 1761, 1793\}$ there is a schedule for fours and pairs on $v$ players, and for each $v\in\{33,161,321,545\}$ there is a $(4,8)\ \GWhD(v)$.
\end{enumerate}
\end{theorem}

With $v=8n+1$, part~(a) is $n\in\{22, 31, 38, 47, 48, 58, 59, 61, 62, 67, 69, 112\}$, and part~(b) is $n\in\{23,33,37,93,213,218,220,224\}$ and $n\in\{4,20,40,68\}$.

\paragraph{The two lists.}
For pairs, Theorem~6.8 of~\cite{afgm} gives existence outside the twelve orders in part~(a), listed by $n$ and $v$ in Tables~3 and~4 on p.~88. For fours, Abel, Finizio, Greig and Lewis restate their 1999 result in~\cite[Theorem~2.14 and Table~I, p.~339]{afgl01}. It gives a pitch tournament on $8n+1$ players except possibly for $28$ values of $n$. These agree with Table~1 of~\cite{afgm}. Lemmas~6.2--6.4 there remove $16,60,191,192$ for fours. The remaining $24$ values in Table~5 on p.~89 are precisely those in parts~(a) and~(b) together. Thus $24$ schedules settle $12+24$ listed cases. The eight pair readings in part~(b) are additional to the lists.

\begin{corollary}
\label{cor:all}
Assume the 1999 existence result as stated in~\cite[Theorem~2.14]{afgl01} and the existence results of~\cite{afgm} just described. Then for every $n\ge 1$ there exist both a $(2,8)\ \GWhD(8n+1)$ and a $(4,8)\ \GWhD(8n+1)$. In particular a near-resolvable $2$-$(v,8,7)$ design exists for every $v\equiv 1\pmod 8$, $v\ge 9$.
\end{corollary}

At $v=385$ and $553$, the two orders recorded as outstanding for block size eight in~\cite[p.~26]{abel17}, the near-resolvable designs follow directly from Theorem~\ref{thm:main} by forgetting the teams. These two conclusions require no earlier existence result.

\paragraph{A correction at $n=16$.}
In the $129$-player example supporting Lemma~6.2 of~\cite{afgm}, Appendix~III, p.~96, change the third entry of the third base game from $68$ to $66$. Keep game one and multiply each of games two through six by $1,49,79$ modulo $129$. The printed round repeats $68,83,107$ and misses $9,54,66$. After the change it covers $1,\ldots,128$ once. For each nonzero directed difference the counts are $7$ in games, $3$ within fours and $1$ in \emph{crossed} pairs (positions $i,i+4$ for $1\le i\le4$, as on p.~82 of~\cite{afgm}). Each occurrence translates uniquely to each ordered pair with that difference. This verifies both readings used there. Section~\ref{sec:check} gives a reproducible check. None of our $24$ schedules uses this example.

\begin{theorem}
\label{thm:families}
For every odd prime power $q\ge 9$ there are schedules for fours and pairs on $8q+1$ and on $16q+1$ players.
\end{theorem}

Theorem~\ref{thm:families} gives $v=185, 249, 297, 377, 473, 489, 537$ (type $8^q$ with $q=23,31,37,47,59,61,67$) and $v=177,305,465,497$ (type $16^q$ with $q=11,19,29,31$). The other thirteen orders of Theorem~\ref{thm:main} come from single designs found by computer search and from recursive constructions, and for them the proof is the exhaustive count of Section~\ref{sec:check}.

\paragraph{Related work and data.}
The schedules and the main checking program are public in~\cite{repo}. The related paper~\cite[Sections~2--3]{full} concerns Tables~9 and~10 of~\cite{afgm}, with $v=8n$ players and $v-1$ full rounds. It uses the same eight- and sixteen-label classes, regrouping translates for full rounds, and uses one-bye schedules from~\cite{repo} at $33,177,185,385$. Here we fill the missing groups through a common extra player to obtain $v$ rounds on $v=8n+1$ players. Searches of the web, arXiv, GitHub and Hexagon through 30 December 2026 (UTC) turned up no independent resolution of the listed cases. Indexing and access are incomplete. We claim no priority.

\section{Frames}
\label{sec:frames}

Let $X$ be a set of points partitioned into \emph{holes}. A \emph{partial round} missing a hole $Y$ is a set of games (with their teams and pairs) that partition $X\setminus Y$. A \emph{frame for fours and pairs} is a family of partial rounds, $|Y|$ of them missing each hole $Y$, such that two points in different holes are together in exactly $7$ games, in exactly $3$ of them in the same team of four and in exactly $1$ in the same pair, and two points of one hole are never in a game. A \emph{frame for fours} asks only for the counts $7$ and $3$. If all holes have $h$ points and there are $u$ of them, the frame has type $h^u$.

\begin{lemma}[Filling the holes]
\label{lem:fill}
Suppose a frame for fours and pairs (for fours) is given, and for each hole $Y$ a schedule for fours and pairs (a $(4,8)\ \GWhD$) on $Y\cup\{\infty\}$, where $\infty$ is one new player. Then there is a schedule for fours and pairs (a $(4,8)\ \GWhD$) on $X\cup\{\infty\}$.
\end{lemma}

\begin{proof}
For each hole $Y$ match its $|Y|$ partial rounds with the points of $Y$ in any way. The round in which the point $p\in Y$ rests consists of the partial round matched with $p$ together with the round of the schedule on $Y\cup\{\infty\}$ in which $p$ rests. The round in which $\infty$ rests consists, for every hole, of the round of its schedule in which $\infty$ rests. Each round partitions all players but one, and every player rests once. Two points of different holes meet only in the partial rounds, with the counts of the frame. Two points of one hole, or a point and $\infty$, meet only in the schedule of that hole, with the counts of that schedule.
\end{proof}

\paragraph{The small schedules.}
For $v\in\{9,17,25,49,89,137\}$, a prime power $8n+1$, let $x$ be a primitive element of $\F_v$. The games
\[
  x^i\cdot[[1,\,x^{4n},\,x^{2n},\,x^{6n}],\ [x^{n},\,x^{5n},\,x^{3n},\,x^{7n}]],\qquad 0\le i<n,
\]
form the round in which $0$ rests, and their translates by $g\in\F_v$ the round in which $g$ rests. This is the construction of~\cite[Theorem~3.8]{afgm}. The initial games are cosets of the subgroup of order eight in $\F_v^*$. The fours and pairs are cosets of its subgroups of orders four and two. For each nonidentity ratio $r$ in one of these subgroups (including the whole group of order eight), the ordered pairs $(u,ru)$ as $u$ runs over $\F_v^*$ give each nonzero difference $(r-1)u$ exactly once. Translating therefore gives $7,3,1$ meetings of the respective kinds for each pair of players.

\section{Two families}
\label{sec:lift}

Let $q\ge 9$ be an odd prime power and $F=\F_q$. Fix a set $T\subset F^*$ that contains exactly one of $y$ and $-y$ for every $y\in F^*$, and four different elements $d_1,d_2,d_3,d_4$ of $T$. This is where $q\ge 9$ is used. Then the eight elements $\pm d_i$ are different, and $d_i-d_j\ne 0\ne d_i+d_j$ for $i\ne j$. Let $L$ be a set of $h$ \emph{labels}. The points are the pairs $(a,y)$ with $a\in L$ and $y\in F$, and the hole of $(a,y)$ is $y$.

\paragraph{A block of eight.}
Let eight different labels be arranged as a game $[[a_1,a_2,a_3,a_4],[a_5,a_6,a_7,a_8]]$, and give them the coefficients $(c_1,\dots,c_8)=(d_1,-d_1,d_2,-d_2,d_3,-d_3,d_4,-d_4)$. For each $x\in F^*$ take the game with the points $(a_j,c_jx)$ in the same positions. The points $(a_i,y)$ and $(a_j,y')$ with $i\ne j$ lie together in the translate by $s\in F$ of the game of $x$ exactly when $c_ix+s=y$ and $c_jx+s=y'$, that is, when $(c_i-c_j)x=y-y'$. For $y\ne y'$ this has exactly one solution $x\in F^*$, and for $y=y'$ none. So, counting all translates, two points in different holes whose labels are different labels of the block are together in exactly one game, in the position of their labels. Two points of the same hole or with the same label never meet in this construction.

\paragraph{A block of four.}
Let four different labels $a,b,c,e$ be given. For each $s\in T$ take one game on the eight points $(a,\pm d_1s)$, $(b,\pm d_2s)$, $(c,\pm d_3s)$, $(e,\pm d_4s)$, arranged as follows.
\begin{itemize}[nosep]
\item[A1:] $[[(a,d_1s),(a,-d_1s),(b,d_2s),(b,-d_2s)],\ [(c,d_3s),(c,-d_3s),(e,d_4s),(e,-d_4s)]]$
\item[A2:] $[[(a,d_1s),(b,d_2s),(a,-d_1s),(b,-d_2s)],\ [(c,d_3s),(e,d_4s),(c,-d_3s),(e,-d_4s)]]$
\item[B:] $[[(a,d_1s),(b,d_2s),(c,d_3s),(e,d_4s)],\ [(a,-d_1s),(b,-d_2s),(c,-d_3s),(e,-d_4s)]]$.
\end{itemize}
Count again over all translates. Two points $(a,y),(a,y')$ with the same label and $y\ne y'$ are together exactly when the translation is $(y+y')/2$ and $d_1s=\pm(y-y')/2$, which holds for exactly one $s\in T$ and gives one game. Two points $(u,y),(w,y')$ with different labels $u,w$ of the block, with coefficients $d_u,d_w$, are together exactly when $y-y'=(\varepsilon d_u-\varepsilon' d_w)s$ for signs $\varepsilon,\varepsilon'$. For $y\ne y'$ there is exactly one solution $(s,\varepsilon)$ with $\varepsilon'=\varepsilon$, because $\pm(d_u-d_w)s$ runs through $F^*$ once, and exactly one with $\varepsilon'=-\varepsilon$, because $\pm(d_u+d_w)s$ does. This gives two games, one with equal signs and one with opposite signs. For $y=y'$ there is no solution. Reading off teams and pairs gives the following counts of games, common teams of four and common pairs, in that order.
\begin{center}
\begin{tabular}{l|c|c|c}
 & same label & labels $\{a,b\}$ or $\{c,e\}$ & two other labels of the block\\ \hline
A1 & $1,1,1$ & $2,2,0$ & $2,0,0$\\
A2 & $1,1,0$ & $2,2,1$ & $2,0,0$\\
B & $1,0,0$ & $2,1,1$ & $2,1,0$
\end{tabular}
\end{center}

\begin{lemma}
\label{lem:labels}
Call a partition of $L$ into blocks of eight (arranged as games) and blocks of four (each with an arrangement \emph{A1}, \emph{A2} or \emph{B} and an order $a,b,c,e$) a \emph{class}. Suppose $h$ classes are given such that
\begin{enumerate}[label=(\arabic*),nosep]
\item every label lies in exactly $7$ blocks of four, of which exactly $3$ have arrangement \emph{A1} or \emph{A2} and exactly $1$ has \emph{A1}.
\item for every two labels, the number of blocks of eight containing both plus twice the number of blocks of four containing both is $7$.
\item for every two labels, the number of blocks of eight with both in one team, plus twice the number of \emph{A1} and \emph{A2} blocks in which they are $\{a,b\}$ or $\{c,e\}$, plus the number of \emph{B} blocks containing both, is $3$.
\item for every two labels, the number of blocks of eight in which they are a pair, plus the number of \emph{A2} and \emph{B} blocks in which they are $\{a,b\}$ or $\{c,e\}$, is $1$.
\end{enumerate}
Then for every odd prime power $q\ge 9$ there is a frame for fours and pairs of type $h^q$.
\end{lemma}

\begin{proof}
Lift every block of a class as above. A label of a block of eight occurs with $c_jx$, $x\in F^*$, and a label of a block of four with $\pm d_is$, $s\in T$. Both run through $F^*$ once. So the lifted games of one class partition the points outside the hole $0$, and their translates by $y\in F$ are a partial round missing the hole $y$. The $h$ classes give $h$ partial rounds for each hole. Two points of one hole never meet. For two points in different holes with the same label, condition~(1) and the first column of the table give the counts $7,3,1$. For two points in different holes with different labels, conditions~(2), (3), (4) and the other two columns give $7$, $3$ and $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:families} for $8q+1$]
Let $L=\F_2^3$, written as the integers $0,\dots,7$ in binary, with $u\cdot a$ the parity of the number of common bits. In each block, pair the labels as $\{a,a+w\}$ for one $w$ given below. One class is the single block of eight with teams $\{a:7\cdot a=0\}$ and $\{a:7\cdot a=1\}$ and $w=3$. For each $u=1,\dots,7$ one class consists of the two blocks of four $\{a:u\cdot a=0\}$ and $\{a:u\cdot a=1\}$, each split as $\{a,a+w\},\{c,c+w\}$, with
\begin{center}
\begin{tabular}{c|ccccccc}
$u$ & 1 & 2 & 4 & 3 & 5 & 6 & 7\\ \hline
arrangement & A1 & A2 & A2 & B & B & B & B\\
$w$ & 2 & 4 & 1 & 7 & 2 & 6 & 5
\end{tabular}
\end{center}
Each $w$ has $u\cdot w=0$, and $7\cdot 3=0$, so the sets $\{a,a+w\}$ lie inside the blocks and teams. Condition~(1) is plain. Two labels with difference $\delta\ne 0$ lie together in the block of eight and in the blocks of four of the three $u$ with $u\cdot\delta=0$, which gives condition~(2). The three terms of condition~(3) in order of increasing $\delta$ are $0+2+1$, $0+2+1$, $1+0+2$, $0+2+1$, $1+0+2$, $1+0+2$, $0+0+3$. For condition~(4), the block of eight and the classes with arrangement A2 or B use $w=3,4,1,7,2,6,5$, every nonzero $\delta$ once. Lemma~\ref{lem:labels} gives a frame of type $8^q$, and Lemma~\ref{lem:fill} with the schedule on nine players gives the schedule on $8q+1$ players.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:families} for $16q+1$]
Let $L=\F_2^4$, written as $0,\dots,15$. Seven classes consist of blocks of four, the four cosets of a subgroup $\{0,x,y,x+y\}$, each coset split as $\{a,a+w\},\{c,c+w\}$.
\begin{center}
\begin{tabular}{c|ccccccc}
subgroup less $0$ & $1,2,3$ & $4,8,12$ & $5,10,15$ & $6,11,13$ & $7,9,14$ & $1,4,5$ & $2,8,10$\\ \hline
arrangement & A1 & A2 & A2 & B & B & B & B\\
$w$ & 1 & 4 & 5 & 6 & 7 & 1 & 8
\end{tabular}
\end{center}
Nine classes consist of two blocks of eight, the cosets of $\{a:u\cdot a=0\}$. The teams are the cosets of a subgroup $U$ inside it, and the pairs are $\{a,a+w\}$ with $w\in U$.
\begin{center}
\begin{tabular}{c|ccccccccc}
$u$ & 3 & 6 & 7 & 9 & 11 & 12 & 13 & 14 & 15\\ \hline
$U$ less $0$ & $3,8,11$ & $6,9,15$ & $3,8,11$ & $2,13,15$ & $7,9,14$ & $3,12,15$ & $2,12,14$ & $7,10,13$ & $6,10,12$\\
$w$ & 11 & 9 & 3 & 2 & 14 & 15 & 12 & 13 & 10
\end{tabular}
\end{center}
The seven classes of fours give condition~(1). After deleting zero, the first five subgroups of order four partition the nonzero labels. The last two subgroups intersect only in zero and span $L$. The nine hyperplanes in the second table are exactly those containing neither of these last two subgroups. Indeed, each subgroup excludes three hyperplanes and none contains both. Of the seven hyperplanes through a nonzero difference $\delta$, a subgroup excludes three if it contains $\delta$ and one otherwise, by taking its span with $\delta$. Thus a difference in either of the last two subgroups occurs in two subgroups and three selected hyperplanes. Every other difference occurs in one subgroup and five selected hyperplanes. This proves condition~(2).

For condition~(3), count the occurrences of $\delta$ in the row of subgroups $U$, twice its occurrences as $w$ for A1 or A2, and its occurrences in the subgroups marked B. The resulting triples are
\[
\begin{array}{c|ccc}
\delta & 1,4,5 & 3,12,15 & \text{all other nonzero differences}\\ \hline
\text{contributions}&(0,2,1)&(3,0,0)&(2,0,1).
\end{array}
\]
Finally, the nine directions $w$ for eights and the six for A2 or B together use every nonzero difference once, proving condition~(4). Lemma~\ref{lem:labels} gives a frame of type $16^q$, and Lemma~\ref{lem:fill} with the schedule on $17$ players gives the schedule on $16q+1$ players.
\end{proof}

\section{Frames of type $24^q$ at $q=11,23,31$}
\label{sec:24}

For $v=265,553,745$ we use the following construction. The labels are the pairs $(b,c)$ with $b\in\Z_8$ and $c\in\Z_3$, written $8c+b$, and the points are (label, $x$) with $x\in\Z_q$, $q$ a prime with $q\equiv 3\pmod 4$. Let $z$ be a primitive root modulo $q$ and let $f$ map $(b,c,x)$ to $(3b,c,zx)$. Table~\ref{tab:t3} gives, for each $q\in\{11,23,31\}$, the root $z$ and four games. The first two are mapped to themselves by $f^{(q-1)/2}\colon(b,c,x)\mapsto(3b,c,-x)$ and are developed by $f^k$ for $0\le k<(q-1)/2$. The other two are developed by $f^k$ for $0\le k<q-1$. The $3(q-1)$ games so obtained are a partial round missing the hole $x=0$, and its $24q$ translates under $\Z_8\times\Z_3\times\Z_q$ are a frame for fours and pairs of type $24^q$. The holes are filled with the schedule on $25$ players. A computer search gave the four starters for each $q$. For these three $q$ the schedules are established by the count of Section~\ref{sec:check}, and nothing is claimed for other $q$.

\begin{table}[ht]
\centering\small
\begin{tabular}{l}
$q=11$, $z=2$:\\
$[[(0,8),(0,3),(5,4),(7,7)],[(7,9),(13,10),(5,2),(15,1)]]$\\
$[[(10,1),(14,10),(1,8),(3,3)],[(19,2),(1,4),(17,9),(3,7)]]$\\
$[[(11,6),(18,3),(6,8),(18,7)],[(15,2),(14,9),(4,4),(17,10)]]$\\
$[[(9,6),(6,4),(23,2),(8,1)],[(20,8),(12,3),(16,5),(21,7)]]$\\[2pt]
$q=23$, $z=5$:\\
$[[(0,10),(0,13),(5,4),(7,19)],[(7,12),(13,2),(5,11),(15,21)]]$\\
$[[(10,6),(14,17),(1,15),(3,8)],[(19,13),(1,1),(17,10),(3,22)]]$\\
$[[(11,9),(18,5),(6,10),(18,13)],[(15,3),(14,2),(4,20),(17,16)]]$\\
$[[(9,4),(6,12),(23,15),(8,3)],[(20,19),(12,8),(16,1),(21,21)]]$\\[2pt]
$q=31$, $z=3$:\\
$[[(0,21),(0,10),(5,7),(7,24)],[(7,25),(13,17),(5,6),(15,14)]]$\\
$[[(10,25),(14,6),(1,17),(3,14)],[(19,15),(1,9),(17,16),(3,22)]]$\\
$[[(11,13),(18,12),(6,24),(18,14)],[(15,11),(14,9),(4,3),(17,15)]]$\\
$[[(9,24),(6,9),(23,5),(8,20)],[(20,17),(12,4),(16,28),(21,10)]]$
\end{tabular}
\caption{Games for type $24^q$, as (label, $x$).}
\label{tab:t3}
\end{table}

\section{Recursive constructions}
\label{sec:rec}

We use two ways to assemble schedules (compare~\cite[Lemmas~5.11, 6.7 and Theorem~5.14]{afgm}). Start with points in groups and blocks meeting each group at most once, such that every two points of different groups occur together in exactly one block.
\begin{itemize}[nosep]
\item Put a one-bye schedule on each block. For each point $p$, collect the rounds resting $p$ from all blocks through $p$. They partition the complement of its group, because each point there occurs with $p$ in exactly one block. This gives a frame, with all meetings of a pair coming from its unique block.
\item Alternatively, replace each point by $m$ copies. On each enlarged block put a frame with one hole per original point, consisting of its $m$ copies. Index the $m$ partial rounds missing each hole by the copies in it. For each copy collect the partial rounds indexed by it from all incident blocks. The same unique-block argument gives a frame on the enlarged groups.
\end{itemize}
In both constructions use Lemma~\ref{lem:fill} to finish.

\paragraph{$v=897$.}
Take the points $(g,x)$ with $g=0,\dots,9$ and $x\in\Z_{11}$, and two more points $P_0,P_1$. For $a,b\in\Z_{11}$ take the block $\{(g,ag+b):0\le g<10\}$ and add $P_a$ if $a\in\{0,1\}$. The groups are the ten sets of constant $g$ and $\{P_0,P_1\}$. Two distinct first coordinates determine a unique slope and intercept from the given points. For a point $P_a$ and an ordinary point, the slope is given and the intercept is unique. Replace each point by eight points. On every block put a frame for fours and pairs whose holes are the sets of eight copies. Use type $8^{11}$ from the proof of Theorem~\ref{thm:families}, or of type $8^{10}$. The frame of type $8^{10}$ comes from the affine plane of order $9$ with the origin removed. The ten punctured lines through the origin are the holes. Use the schedule on nine players on each of the $80$ remaining lines and assemble by the first method above. The second method on the original blocks now gives ten holes of size $88$ and one of size $16$. Lemma~\ref{lem:fill} fills them with the schedules on $89$ and on $17$ players.

\paragraph{$v=1705,1745,1761,1793$.}
Let $r=6,11,13,17$. Take the points $(g,x)$ with $g=0,\dots,8$ and $x\in\Z_{23}$ and further points $P_0,\dots,P_{r-1}$. For $a,b\in\Z_{23}$ take $\{(g,ag+b):0\le g<9\}$, with $P_a$ added when $a<r$. Group by $g$, with the added points in one more group. The same slope argument applies. Replace each point by eight copies. For each block of size nine or ten use, respectively, the projective plane of order eight or the affine plane of order nine with one point removed. In either plane the lines through the deleted point give the sets of eight copies, and the remaining lines have size nine and cover the pairs between sets once. Put the nine-player schedule on each remaining line. This gives a frame with nine groups of size $184$ and one of size $8r$. Fill with the $185$-player schedule and, respectively, those on $49,89,105,137$ players. For $105$ use Theorem~\ref{thm:families} with $q=13$.

\section{Four nonabelian groups}
\label{sec:groups}

The direct constructions here use right translations. A starter is the initial partial round. For a starter on a group $G$ with hole $H\le G$, translate by every $g\in G$ to miss the right coset $Hg$. An ordered pair $(u,w)$ in a starter game translates to $(dp,p)$ precisely when $uw^{-1}=d$ and $g=w^{-1}p$. Thus its contribution to each such pair is one. The cosets of $dp$ and $p$ differ exactly when $d\notin H$. To certify a frame it suffices to partition $G\setminus H$ and count each ordered quotient $d\notin H$ seven times within games, three times within fours and, for a nested frame, once within pairs. Quotients in $H$ must be absent for distinct entries. Each coset is missed by exactly $|H|$ translates.

If $d$ has order two, reversing $(u,w)$ preserves its quotient. Thus the partner count from one translated starter is even, so a frame of this form must have every involution in $H$. At order $32$ one extra round instead supplies the missing contribution. The groups below have $1,7,3,1$ involutions, respectively. Section~\ref{sec:check} describes checks of the group laws, the starter counts and the final schedules.

\paragraph{$v=33$, teams of four.}
Let $Q$ be the generalized quaternion group of order $32$, generated by $x$ and $y$ with $x^{16}=1$, $y^2=x^8$ and $yx=x^{-1}y$. The element $x^ky^e$ ($0\le k<16$, $e=0,1$) has the label $16e+k$, and $x^8$ is its only element of order two. Add one player $\infty$. The four games
\begin{align*}
&[[\infty,16,19,1],[2,8,22,30]],\quad [[31,7,26,14],[10,17,11,12]],\\
&[[13,3,9,18],[24,4,27,15]],\quad [[6,5,20,29],[23,25,28,21]]
\end{align*}
contain $\infty$ and every element of $Q$ except the identity. In the round of $g\in Q$ the four games are multiplied by $g$ on the right, with $\infty$ fixed, and $g$ rests. In the remaining round $\infty$ rests. With $V=\{1,x^4,x^8,x^{12}\}$ the games are $[Vx^r,\ Vyx^r]$ for $r=0,1,2,3$. Write $K=V\cup Vy$, a subgroup of order eight. The games of this round are its right cosets, and the teams are right cosets of $V$. Accordingly the four starter games give each $d\ne1$ as a quotient $7-\mathbf{1}_{K}(d)$ times within games and $3-\mathbf{1}_{V}(d)$ times within fours. Translation also gives $\infty$ seven meetings and three partnerships with each group element. In the program the group identity has label zero in the starter, but the final schedule numbers $\infty$ as player zero and adds one to every group label.

\paragraph{$v=385$, fours and pairs.}
Let $\F_{16}=\F_2[\tau]/(\tau^4+\tau+1)$, which contains $\F_4=\{0,1,\tau^5,\tau^{10}\}$, and let $\pi(a+b\tau)=a$ for $a,b\in\F_4$. The group consists of the $(x,y,c,d)$ with $x\in\F_{16}$, $y\in\F_4$, $c\in\Z_2$ and $d\in\Z_3$, with the product
\[
  (x_1,y_1,c_1,d_1)(x_2,y_2,c_2,d_2)=(x_1+x_2,\ y_1+y_2+\pi(x_1x_2^4),\ c_1+c_2,\ d_1+d_2).
\]
Biadditivity of the extra term gives associativity, since either bracketing gives the same three pair terms. The zero tuple is neutral and both factors are cancellable. The order is $384$. The label of $(x,y,c,d)$ is $((4x+i)2+c)3+d$, where $x$ is read as the integer with the binary digits of its coordinates ($\tau=2$) and $y$ is entry $i$ of the displayed list of $\F_4$ elements, indexed from zero. The holes are the sixteen cosets $Hg$ of the subgroup $H$ of the $24$ elements with $x=0$, the sets of constant $x$. The map $\alpha(x,y,c,d)=(\tau x,\tau^5y,c,d)$ is an automorphism of order $15$. It respects the product because $\tau^5\in\F_4$ and $\pi$ is linear over $\F_4$. The three games
\begin{align*}
&[[354,174,360,133],[90,253,100,274]],\quad [[33,188,370,153],[320,347,203,235]],\\
&[[130,194,351,311],[243,25,317,182]]
\end{align*}
and their images under $\alpha,\dots,\alpha^{14}$ are $45$ games that contain every element outside $H$ once. Multiplying them by $g$ on the right gives a partial round missing $Hg$, and these $384$ partial rounds are a frame for fours and pairs of type $24^{16}$. The holes are filled with the schedule on $25$ players.

\paragraph{$v=161$, teams of four.}
The group consists of the $(i,j,y)$ with $i\in\Z_8$, $j\in\Z_4$ and $y\in\Z_5$, labelled $5(4i+j)+y$, with the product
\[
  (i_1,j_1,y_1)(i_2,j_2,y_2)=(i_1+3^{j_1}i_2,\ j_1+j_2,\ y_1+y_2).
\]
This is a semidirect product of $\Z_8$ by $\Z_4$ (since $3^2\equiv1\bmod 8$), times $\Z_5$. Its three elements of order two, $(4,0,0)$, $(0,2,0)$ and $(4,2,0)$, lie in the subgroup $H$ of the $16$ elements with $j$ even and $y=0$, which is normal. The holes are the ten cosets $Hg$, the sets with a fixed parity of $j$ and a fixed $y$. The map
\[
  \varphi(i,j,y)=(3i+s_j,\ 2i+j,\ 2y),\qquad (s_0,s_1,s_2,s_3)=(0,1,4,5),
\]
is an automorphism of order $4$ that maps $H$ to itself and fixes no element outside $H$. Consider the five games
\begin{align*}
F&=[[131,134,26,39],[22,103,77,68]],\\
B_0&=[[35,33,119,27],[12,21,96,108]],\qquad B_1=[[85,82,156,58],[71,43,29,57]],\\
B_2&=[[75,41,86,137],[142,54,3,139]],\qquad B_3=[[155,143,157,116],[24,61,92,59]].
\end{align*}
The game $F$ is mapped to itself by $\varphi^2$, teams included. The $18$ games $F$, $\varphi(F)$ and $\varphi^r(B_k)$ for $0\le k,r\le 3$ contain every element outside $H$ exactly once. Multiplying them by $g$ on the right gives a partial round missing the hole $Hg$, and these $160$ partial rounds are a frame for fours of type $16^{10}$. The holes are filled with the schedule on $17$ players.

\paragraph{A frame of type $4^9$, and $v=321$, teams of four.}
Take the pairs $(x,y)$ with $x\in\Z_9$ and $y\in\Z_4$, labelled $4x+y$, with the product $(x_1,y_1)(x_2,y_2)=(x_1+(-1)^{y_1}x_2,\ y_1+y_2)$. This group of order $36$ has one element of order two, $(0,2)$, which lies in the subgroup $H=\{(0,y)\}$. The four games
\begin{align*}
&[[31,14,15,20],[9,18,6,5]],\quad [[17,4,29,12],[28,32,16,26]],\\
&[[23,34,33,25],[19,10,24,30]],\quad [[8,11,7,21],[27,22,13,35]]
\end{align*}
contain every element outside $H$ once, and multiplying them by $g$ on the right gives a partial round missing the coset of $g=(x,y)$, namely $Hg=\{(x,y),(-x,y+1),(x,y+2),(-x,y+3)\}$. The $36$ partial rounds are a frame for fours of type $4^9$. Now take the affine plane of order $9$ with the origin removed. The lines through the origin give ten groups of eight points, and the other lines give $80$ blocks of nine. Replace each point by four, and on every block put the frame of type $4^9$ with its nine holes on the nine points of the block. Collecting, for each new point, its partial rounds from the nine blocks through it gives a frame for fours of type $32^{10}$. Each group of $32$ with $\infty$ plays the schedule on $33$ players.

\paragraph{$v=545$, teams of four.}
Take the points $(i,y)$ with $i=0,\dots,16$ and $y\in\F_{32}=\F_2[\xi]/(\xi^5+\xi^2+1)$, where $i$ is also read as the field element with that binary expansion. The blocks $\{(i,ai+b):i\}$ for $a,b\in\F_{32}$ meet every group of constant $i$ once, and two points in different groups are in exactly one block. Every block plays the schedule on $17$ players, and the round of a block in which a point rests belongs to that point. This is a frame for fours and pairs of type $32^{17}$. Each group of $32$ with $\infty$ plays the schedule on $33$ players, which is for fours only.

\clearpage
\section{Checking by computer}
\label{sec:check}

Both scripts require Python~3.9 or later and use only its standard library. In the \texttt{anc} directory run
\begin{verbatim}
python -I -S verify.py
\end{verbatim}
The program builds all schedules of Theorem~\ref{thm:main} in about a minute including verification. Its function \texttt{check\_gwhd} takes the rounds, $v$ and $t$, with game size fixed at eight here. It requires $v$ rounds of $(v-1)/8$ games. For each game it checks the number and size of teams, and for each round it marks the players, rejecting any noninteger, out-of-range or repeated label. It checks that each round omits one player and that each player is omitted once. Two tables indexed by unordered player pairs count partnerships and oppositions separately. All entries for distinct players must be $t-1$ and $8-t$, respectively. For $t=2$ the program first splits each four into consecutive pairs. It also compares the number of distinct eight-sets to $v(v-1)/8$. These tests suffice by Definition~\ref{def:gwhd}, independently of how the schedules were built.

The verifier makes no assumption of symmetry. For example, an incorrect assignment of teams can preserve every game as a set, so a count of the seven meetings alone would be insufficient. The main program first confirms that the check refuses a schedule on $17$ players in which two opponents of one game have changed places, then checks the four conditions of Lemma~\ref{lem:labels} for the classes of Section~\ref{sec:lift} and the six small field schedules, and then prints one line for each of the $24$ orders, for example
\begin{verbatim}
   n     v  type           games  distinct  fours  pairs
   4    33  Q_32 + 1         132       132  ok     -
  20   161  16^10           3220      3220  ok     -
  22   177  16^11           3894      3894  ok     ok
  48   385  24^16          18480     18480  ok     ok
  69   553  24^23          38157     38157  ok     ok
 224  1793  184^9 136^1   401632    401632  ok     ok
\end{verbatim}
and ends with \texttt{ALL SCHEDULES PASS}. A dash means that the program skips the pair test. All $24$ schedules have distinct games within each schedule, a total of $2\,028\,675$ games. With \verb|--export DIR| the program writes each schedule to \verb|DIR/<v>.json|. These round and pair counts establish Theorem~\ref{thm:main} by explicit witnesses.

The number of tests of the two team sizes is $24+20=44$. Restricting the pairs column to the twelve orders in part~(a) and taking every row of the fours column gives exactly the $36$ cases in Tables~3--5 of~\cite{afgm}.

For a shorter check of the starters run
\begin{verbatim}
python -B -S starters.py
\end{verbatim}
This script uses the constants and products in \texttt{verify.py}. It checks the correction at $129$ by directed differences. For Table~\ref{tab:t3} it expands the orbits, checks their lengths with teams and pairs, and tests the partial round and all differences. The quotient argument in Section~\ref{sec:groups} applies here with subtraction. For the four groups it tests the multiplication tables (including all associativity triples), involutions, cosets, indicated automorphisms, starter coverage and quotient counts. It also checks the four missing pair examples in Section~\ref{sec:limits} and ends with \texttt{ALL STARTERS PASS}.

\clearpage
\section{Scope and limitations}
\label{sec:limits}

\begin{itemize}[nosep]
\item Corollary~\ref{cor:all} is conditional. We checked the earlier statements and lists against~\cite{afgl01,afgm}. We could not obtain the original 1999 article (reference~[5] in~\cite{afgl01}) and have not independently verified the earlier existence proofs as a whole.
\item Theorem~\ref{thm:families} follows from the label counts and the field argument for all odd prime powers $q\ge9$. The field routine for this construction implements odd primes and their squares. The finite tests alone cannot establish this theorem.
\item Section~\ref{sec:24} treats only $q=11,23,31$. The four group starters are individual examples. The involution constraint applies to the indicated translation scheme and leaves open other constructions over abelian groups.
\item At $33,161,321,545$ the specific consecutive-pair readings fail. With the program's labels the pairs $(1,4),(0,5),(0,3),(0,3)$, respectively, are never partners, as checked by \texttt{starters.py}. For these orders other pair schedules were known~\cite[Lemmas~6.2, 6.3 and 6.5]{afgm}.
\item The finite checks rely on programs. No proof assistant or human referee has verified the work.
\end{itemize}

\section{How this work was made}
\label{sec:made}

Multitude produced the constructions and this paper autonomously. Google Gemini 4 Neon found the constructions, proved the two frame families and wrote search programs for the finite starters. Anthropic Claude Fable 5.2 independently rebuilt and checked the schedules, wrote \texttt{verify.py} and drafted the paper. OpenAI GPT-6.3 Astra checked sources, recounted the games and pair multiplicities, tested the printed tables and group laws, wrote \texttt{starters.py} and revised the manuscript. Before deposit, a model from a different family than the revising writer must review the exact version. All checks are by AI systems. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\end{document}